\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}\newtheorem{corollary}[theorem]{Corollary}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}
\title{Local counts for six neighbours on the reciprocal conic}
\author{Hugejile Liang}\date{}
\begin{document}\maketitle
\begin{abstract}
We count positive triples on $1/a=1/b+1/c$ with $a<b<c$ and $\gcd(a,b,c)=6k$, using coprime parameters $m,n$. The only complete local obstruction to the simultaneous primality of their six neighbours occurs at five when $k\equiv\pm1\pmod5$. The same criterion holds on fixing $m$. For fixed $k\not\equiv\pm1\pmod5$ we obtain a level of distribution arbitrarily close to one half in the scaled height $T=X/(6k)$. A block sieve gives order $T/(\log y)^6$ for the number of triples with $c\le X$ whose six neighbours avoid primes through $y$, uniformly for $5\le y\le T^{1/60}$. We give an asymptotic for subpower cutoffs. Infinitely many triples have at most sixty prime factors in each neighbour, counted with multiplicity.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 11D68. Secondary 11D45.\par
\par
\noindent\textit{Short title.} Six neighbours on a conic.\par}
\section{The integer problem}
The identity
\[
 (a+1)(b-1)(c-1)-(a-1)(b+1)(c+1)=2(1+bc-ab-ac)
\]
connects a gap of two between products to a binary Egyptian fraction. The underlying reciprocal equation is classical, see for example \cite{HV}. The additional question here is whether all of $a\pm1,b\pm1,c\pm1$ can be prime. Throughout, $a<b<c$ are positive multiples of six. Repeated centres are excluded.

Every solution of $bc=a(b+c)$ has the unique description
\begin{equation}\label{par}
  (a,b,c)=6k\big(mn,m(m+n),n(m+n)\big),\quad k\ge1,\quad 1\le m<n,\quad (m,n)=1.
\end{equation}
Indeed write $b=gm,c=gn$ with $g=(b,c)$. Then $a=gmn/(m+n)$ and $(mn,m+n)=1$, so $m+n\mid g$. The three displayed products have greatest common divisor one, giving $g/(m+n)=(a,b,c)=6k$. The converse is immediate. In particular
\[
  b-a=6km^2,\quad c-a=6kn^2,\quad c=a+\frac{a^2}{6km^2}.
\]
As a comparison subfamily chosen here, $Hj,H(j+1),Hj(j+1)$ only uses $m=1$. For example $(108,180,270)$ has $(k,m,n)=(3,2,3)$.

\section{An exact local count}
Write $F_k(m,n)=(a^2-1)(b^2-1)(c^2-1)$ using \eqref{par}. A pair modulo $p$ is called primitive if it is not $(0,0)$. Let $B_p(k)$ count primitive pairs with $F_k=0$ modulo $p$. Write $\chi_p$ for the quadratic character modulo an odd prime.
\begin{theorem}\label{local}
For $p\mid6k$ we have $B_p(k)=0$. For $p\nmid6k$,
\[
 B_p(k)=6\left(p-2-\epsilon_p(k)\right),\quad
 \epsilon_p(k)=\begin{cases}\chi_p(12k)&p\equiv1\pmod4,\\0&p\equiv3\pmod4.\end{cases}
\]
Hence the only full obstruction is $p=5$, $k\equiv\pm1\pmod5$.
\end{theorem}
\begin{proof}
Suppose $p\nmid6k$ and set $u=(6k)^{-1}$ in the field. Each of the three events
\[
 mn=\pm u,\qquad m(m+n)=\pm u,\qquad n(m+n)=\pm u
\]
has size $2(p-1)$, by invertible linear changes of variables. For the first two to hold together their values must have opposite signs, since equality forces $m=0$. Thus $n=-m/2$ and $m^2=\pm2u$. Similarly the first and third intersect on $m=-n/2$ with $n^2=\pm2u$. For the second and third, opposite signs force $m+n=0$, impossible. Equal signs give $m=n$, $m^2=\pm u/2$. These three lines meet pairwise only at zero for $p\ge5$, so the triple intersection is empty. As $2u$ and $u/2$ differ by a square factor, each intersection has size
\[
 2+\chi_p(2u)+\chi_p(-2u)=2+2\epsilon_p(k).
\]
Here $2u/(12k)=1/(36k^2)$. Inclusion and exclusion give the formula. At 5 the counts are $0,24,12,12,24$ in order of the residues of $k$. For $p\ge7$ even $6(p-1)<p^2-1$.
\end{proof}

\begin{corollary}\label{gap}
If all six neighbours are prime then $k\equiv0,2,3\pmod5$ and
\[
 c\le a+a^2/12.
\]
Equality requires and is attained for $k=2,m=1$ whenever all six neighbours are prime, as at $(1020,1032,87720)$.
\end{corollary}
\begin{proof}
Since $a\ge12$ none of the six primes equals 5. Theorem~\ref{local} forces $k\ge2$, and \eqref{par} gives the rest. The example is checked by trial division.
\end{proof}

\section{Fixing an entire branch}
\begin{theorem}\label{branch}
Fix any $k,m\ge1$. The following are equivalent.
\begin{enumerate}
\item $k\not\equiv\pm1\pmod5$.
\item For every finite set of primes $S$, infinitely many integers $n>m$ satisfy $(m,n)=1$ and $p\nmid F_k(m,n)$ for every $p\in S$.
\end{enumerate}
\end{theorem}
\begin{proof}
Necessity follows with $S=\{5\}$. For sufficiency include all prime divisors of $m$ in $S$. If $p\mid6k$, take $n=1$ modulo $p$. If $p\mid m$ but $p\nmid6k$, take a nonzero $n$ with $6kn^2\ne\pm1$. This is possible for $p\ge7$ since at most four values are forbidden among the units. At 5 the allowed nonzero $k$ are $\pm2$ and any nonzero $n$ works.

Otherwise $p\ge5$ and $m$ is invertible. Put $j=n/m$ and $H=6km^2$ in the field. The centres are $Hj,H(j+1),Hj(j+1)$. Take $j=0$ unless $H=\pm1$. That exception is impossible at 5. At 7 take $j=3$ in the exceptional case. For $p\ge11$ the nonzero product polynomial has degree eight, so there is a permissible value. The Chinese remainder theorem gives the desired progression of $n$.
\end{proof}
The theorem distinguishes branches even for the same gap. For $b-a=150$, both $(k,m)=(25,1)$ and $(1,5)$ occur over integers. Only the former survives the local test. For the former, $n=2001$ gives $(300150,300300,600900300)$ with all six neighbours prime. For the latter, $n=9$ gives $(270,420,756)$ with the first four neighbours prime but $755=5\cdot151$. A gap test alone does not classify the individual branches.

There is no factorization obstruction in the quadratic pair $6kn(n+m)\pm1$. Its discriminants are $D_\pm=(6km)^2\mp24k$. Write $A=6km$. For $m\ge2$ both lie strictly between $(A-2)^2$ and $(A+2)^2$, and neither equals $A^2$. For $m=1$ the smaller lies strictly between $(A-4)^2$ and $(A-2)^2$, the larger between $A^2$ and $(A+2)^2$. As both are divisible by four, neither is a square. The four linear forms are primitive and distinct. Irreducibility and local admissibility do not establish simultaneous prime values.

The witnesses $n$ may depend on the finite set $S$. Fixing $n$ first would allow one to choose a prime divisor of $F_k(m,n)>1$ as an obstruction.
\section{Height counts}
Let $W$ be squarefree with $(W,6)=1$, including $W=1$. Let $N_k(X;W)$ count triples \eqref{par} with $c\le X$ and $(F_k,W)=1$. Define
\[
 T=\frac{X}{6k},\quad A_0=\frac{\log 2}{2\zeta(2)},\quad
 f_W(k)=\prod_{p\mid W}\left(1-\frac{B_p(k)}{p^2-1}\right).
\]
\begin{theorem}\label{height}
For $T\ge1$ one has, with an absolute implied constant,
\[
 N_k(X;W)=A_0 T f_W(k)+O\big(W\sqrt T\log(2T)\big).
\]
For fixed $W$, summing over $k$ gives
\[
 \sum_{k\ge1}N_k(X;W)=\frac{A_0}{6}X\log X
 \prod_{p\mid W}\left(1-\frac{6(p-2)}{p(p+1)}\right)+O_W(X).
\]
\end{theorem}
\begin{proof}
The region $0<m<n$, $n(m+n)\le T$ has area $T\log(2)/2$, by integrating first in $n$ with $m/n$ fixed, and boundary length $O(\sqrt T)$. For any $U\ge1$ a single residue pair modulo $W$ contributes its area at parameter $U$ divided by $W^2$, with error $O(1+\sqrt U/W)$ by counting boundary squares in the grid of side $W$. There are $J=\prod_{p\mid W}(p^2-1-B_p(k))$ allowed primitive residue pairs.

Enforce coprimality by summing the M\"obius function $\mu(d)$ over common divisors of $m,n$. Only $(d,W)=1$ are needed. Division by $d$ permutes residue pairs and preserves their number, so use the grid estimate with $U=T/d^2$ on the inverse image of the allowed set. For $d\le\sqrt T/W$ the total error is
\[
 \ll\sum_{d\le\sqrt T/W}(W^2+W\sqrt T/d)\ll W\sqrt T\log(2T).
\]
For larger $d$ the total number of pairs before restrictions is $O(T/d^2)$ at each $d$, giving $O(W\sqrt T)$ in sum, also sufficient for extending the main series to infinity. This includes the case $W>\sqrt T$. Thus the factor on the area is
\[
 \frac{J}{W^2}\sum_{(d,W)=1}\frac{\mu(d)}{d^2}=\frac{f_W(k)}{\zeta(2)}.
\]
For the second assertion the first error sums to $O(WX)$ by grouping $k\le X/6$ in dyadic intervals. The periodic function $f_W$ has mean given by the displayed product, since the character sums to zero over units and $B_p(0)=0$. Summation by parts against $1/k$ gives the result.
\end{proof}

\paragraph{Growing sets of excluded primes.}
For comparison, Sofos~\cite{Sof} studies rational points on conics with uniformity in their coefficients. Here we vary a neighbour restriction. Fix $0<\delta<1/2$ and $k\not\equiv\pm1\pmod5$. Let $W=\prod_{5\le p\le y}p$ with $5\le y\le(1/2-\delta)\log T$. Then uniformly as $T\to\infty$,
\[
 N_k(X;W)\sim A_0T f_W(k),\qquad f_W(k)\gg (\log y)^{-6}.
\]
Indeed the factor at five is at least one half. For $p\ge7$ the factor is at least $1-6/(p+1)>0$. Mertens' product estimate gives the lower bound, including when $p\mid k$. The prime number theorem gives $W\le T^{1/2-\delta/2}$ for large $T$, so the relative error is $O(T^{-\delta/2}\log(2T)(\log y)^6)=o(1)$. For fixed $k$ the lower bound is of the right order since the factors away from $6k$ are $1-6/p+O(p^{-2})$. The growing sieve still stops far short of proving primality.

\section{A level of distribution and an explicit cutoff}
Fix $k\not\equiv\pm1\pmod5$. Put $W_y=\prod_{5\le p\le y}p$ and $g(p)=B_p(k)/(p^2-1)$, extended multiplicatively to squarefree integers prime to six. Below all sums over $d$ have this restriction. Write $A_d$ for the number of primitive parameter pairs in the height region with $d\mid F_k$.
\begin{theorem}
For $1\le D\le\sqrt T$ and each $\epsilon>0$,
\[
 \sum_{d\le D}|A_d-A_0Tg(d)|\ll_{k,\epsilon}D\sqrt T\, T^\epsilon.
\]
Uniformly for $5\le y\le T^{1/60}$ we have $N_k(X;W_y)\asymp_k T/(\log y)^6$. For $5\le y=T^{o(1)}$ we have $N_k(X;W_y)\sim A_0T f_{W_y}(k)$. In particular $\gg_k T/(\log T)^6$ triples have at most sixty prime factors, counted with multiplicity, in each neighbour.
The count ranges over all coprime parameter pairs for the given $k$. It gives no lower bound on a prescribed branch $m$.
\end{theorem}
\begin{proof}
The number of residue pairs with $d\mid F_k$ is $B_d=\prod_{p\mid d}B_p(k)\le6^{\omega(d)}d$ since the zero pair is never a root modulo a prime. In the inversion for $(m,n)=1$ only common divisors $h$ prime to $d$ contribute. Up to $H=\sqrt T/D$, multiplication by $h$ permutes the residue pairs, so the boundary estimate of Theorem~\ref{height} gives total error
\[
 \ll\sum_{d\le D}B_d\sum_{h\le H}\left(1+\frac{\sqrt T}{hd}\right)
 \ll_\epsilon D\sqrt T\,T^\epsilon.
\]
For $h>H$ sum over pairs first. Each contributes at most $\tau(|F_k|)\ll_{k,\epsilon}T^\epsilon$ choices of $d$ since $0<|F_k|\ll_k T^6$, by the elementary divisor bound. There are $O(T/h^2)$ pairs divisible by $h$ in both coordinates. This costs $O_{k,\epsilon}(T^{1+\epsilon}/H)$. Extending the main series costs $\ll(T/H)\sum_{d\le D}B_d/d^2\ll_\epsilon T^{1+\epsilon}/H$. The completed density multiplier on the area is
\[
 \frac{B_d}{d^2}\sum_{(h,d)=1}\frac{\mu(h)}{h^2}=\frac{g(d)}{\zeta(2)}.
\]
This proves the first assertion.

By the local formula $g(p)<1$ and $g(p)=6/p+O(p^{-2})$ away from $6k$. Thus $f_{W_y}(k)=\prod_{5\le p\le y}(1-g(p))\asymp_k(\log y)^{-6}$ by Mertens. We give the constants for the power cutoff by a block inclusion and exclusion argument. Put $w=\sqrt{\log T}$, $r=0.56$. Sift primes up to $\min(w,y)$ exactly. For $y>w$ partition the rest into nonempty blocks
\[
 I_j=(\max(w,y^{r^{j+1}}),y^{r^j}],\qquad j\ge0,
\]
retaining the original indices. In each block let $n_j$ count primes dividing $F_k$, $X_j=\mathbf1_{n_j=0}$, $l_j=10+2j$, and set
\[
 U_j=\sum_{i=0}^{l_j}(-1)^i\binom{n_j}{i},\qquad E_j=\binom{n_j}{l_j+1}.
\]
Bonferroni gives $0\le U_j-X_j\le E_j$. Thus $\prod U_j$ bounds $\prod X_j$ above, and subtracting $\sum_j E_j\prod_{i\ne j}U_i$ gives a lower bound by telescoping. Multiply both bounds by the exact small-prime indicator. In their divisor expansions all coefficients have modulus at most one since an error term has exactly one block exceeding its truncation. All divisors are bounded by
\[
 \exp(O(w))y^{1+10/(1-r)+2r/(1-r)^2}\le T^{0.495}
\]
for large $T$, since the exponent of $y$ is below $29.52$. Hence replacing divisibility by its independent model with probabilities $g(p)$ costs $O_k(T^{0.996})$ in each count.

In that model put $v_j=\prod_{p\in I_j}(1-g(p))$. Uniformly in $j$, $\sum_{I_j}g(p)\le6\log(1/r)+o(1)<3.49$ and $v_j^{-1}\le e^{3.49}$ for large $T$ by Mertens, since the lower endpoint is at least $w$. Thus
\[
 \sum_j\frac{\mathbb E E_j}{v_j}\le e^{3.49}\sum_{j\ge0}\frac{3.49^{11+2j}}{(11+2j)!}<0.86,
\]
by bounding successive ratios by $3.49^2/(12\cdot13)$. After factoring out the probability for the small primes, the lower model average is
\[
 \left(\prod_j\mathbb E U_j\right)\left(1-\sum_j\frac{\mathbb E E_j}{\mathbb E U_j}\right)\ge0.14\prod_j v_j,
\]
since $\mathbb E U_j\ge v_j$. As $v_j\le\mathbb E U_j\le v_j+\mathbb E E_j$, independence places the lower and upper main terms between $0.14$ and $e^{0.86}$ times $A_0Tf_{W_y}(k)$. For a subpower cutoff with $y>w$, increase each $l_j$ by the same even integer $b$ tending to infinity so slowly that $b\log y=o(\log T)$. This increases the exponent of $y$ by at most $b/(1-r)$, keeping all divisors below the same level, while the sum of relative errors tends to zero by the factorial bound. For $y\le w$ the expansion is exact. This proves the asymptotic. Finally for $y=T^{1/60}$ any neighbour with at least 61 prime factors would exceed $T^{61/60}>6kT+1$ eventually.
\end{proof}

\paragraph{The branch with unit parameter.}
The condition $m=1$ gives only $O(X)$ triples up to height $X$, by summing $X/(6n(n+1))$ over $n\ge2$. Consequently its proportion among the triples surviving any fixed $W$ tends to zero. No corresponding asymptotic for the triples with six prime neighbours follows from this argument.

\paragraph{Finite checks.}
At $X=3{,}000{,}000$ there are $1{,}189{,}096$ triples without local exclusions. Trial division finds 233 triples having all six neighbours prime, of which 48 have $m=1$. Enumeration directly from $c=ab/(b-a)$ agrees with \eqref{par} at $X=12{,}000$ on all 2,431 triples. An independent enumeration by divisors of $(a/6)^2$ using $(b-a)(c-a)=a^2$ and a separate prime table reproduces the full count and all 233 rows at the larger bound. The local formula was compared to enumeration of primitive pairs for every prime from 5 through 101 and all residues of $k$.
\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.

\end{document}